\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,left=1.06in,right=1.06in,top=1in,bottom=1in,headheight=15pt,headsep=20pt]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{newtxtext}
\usepackage{amsmath,amsthm,newtxmath}
\usepackage{microtype,booktabs,xcolor,fancyhdr}
\definecolor{teal}{HTML}{2D507F}
\definecolor{ink}{HTML}{1B2D3D}
\definecolor{muted}{HTML}{4E6372}
\usepackage[linkcolor=teal,citecolor=teal,urlcolor=teal,colorlinks,bookmarksopen,pdftitle={When can a private winner preserve welfare?},pdfauthor={Joshua Nunley}]{hyperref}
\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{0pt}{-17pt}{7pt}{\normalfont\fontsize{17}{20}\selectfont\bfseries\color{ink}}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{0pt}{-11pt}{4pt}{\normalfont\sffamily\fontsize{12}{15}\selectfont\bfseries\color{teal}}}
\makeatother
\renewcommand{\subsectionmark}[1]{}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\pos}[1]{(#1)_+}
\newcommand{\ind}{\mathbf 1}
\newcommand{\para}[1]{\par\smallskip\textbf{#1.}\enspace}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\fontsize{24}{27}\selectfont\bfseries When can a private winner\\[1pt]preserve welfare?\par}
\vspace{9pt}
{\large Joshua Nunley\par}
\end{center}
\begin{abstract}
A trusted election authority sees rankings and releases one winner. How much worst-case welfare is lost if all output probabilities must be stable under changing one ballot? We determine the sharp loss under pure differential privacy for electorates growing faster than the full-ranking distortion scale. We identify the finite threshold for the rescaled privacy budget at which the unrestricted leading constant is recovered. Below the critical scale an integer minimum gives an equivalent even when only a few ballot changes matter. Under approximate privacy, treating each possible winner separately can give the wrong constant. We obtain a sharp bound in a sparse regime by comparing several completions of the same first ballot. We also give all-size order bounds, a logarithmic transition and an incentive comparison. Limiting profitable deviations at the same multiplicative rate can preserve the unrestricted coefficient in a regime where privacy loses an unbounded factor. The results allow individual, unobserved utility totals within a known ratio.
\end{abstract}

\section{The question}

A rare alternative may be optimal for the voters who care most about the result. Under pure privacy any rule with a positive worst-case welfare guarantee must give that name some chance of winning before any of its supporters arrive. Indeed, it must have positive probability when everyone cares only about it, and positivity propagates along single-ballot changes. Additive privacy allows zeros. For example, random dictatorship has $(0,1/n)$ privacy. At the same time great numbers of alternatives can share the same rank, each requiring its own welfare guarantee. We ask how these demands compete for the mass of a \emph{single} lottery.

There are $m\ge2$ alternatives and $n\ge1$ voters. Each voter reports a strict ranking. Nonnegative utilities weakly decrease down it, and each voter has total in $[1,B]$. This is equivalent to positive totals with ratio at most $B$, by common rescaling. All results include $B=1$. The authority sees neither the totals nor the individual utilities. Requiring strict utility orders gives the same worst ratios by perturbing at fixed totals. A trusted authority may use any computation on all ballots, revealing just one name. For all profiles differing in one ranking and all events $S$ we require, in both directions,
\begin{equation}\label{private}
                         p'(S)\le e^\eta p(S)+\beta ,
       \qquad \eta\ge0,\quad 0\le\beta\le1 .
\end{equation}
The case $\beta=0$ is pure privacy. At $\eta=0$ this bounds total variation. Neither a public transcript of replies nor release of the lottery itself is assumed.

At sincere reports let $G$ be $m$ times the best attainable worst-case fraction of optimal welfare, where welfare is the average utility of the winner in expectation over the lottery. Thus distortion is $m/G$, and uniform choice guarantees $G\ge1$. Write
\[
 k=\sqrt{mB},\qquad R=m/k,\qquad
 C=\sup_{r,x}\sum_{j=1}^r x_j(1-X_j)/j,\qquad
 \kappa=2\sqrt C ,
\]
where $x$ ranges over finite nonnegative lists with $X_j=\sum_{l\le j}x_l$ and $X_r\le1$. The scalar $\kappa=1.0921056\ldots$ is the unit-sum coefficient of \cite{cost}. We use natural logarithms.

\begin{thm}[Pure privacy]\label{pure}
Suppose $R\to\infty$, and define the integer minimum
\[
                H=\min_{1\le j\le n}\left\{e^{j\eta}
                                        +\frac{n-j}{Bj}\right\}.
\]
If $n/k\to\infty$, then with $v=\max\{\sqrt C,R/H\}$,
\[
                         \frac mG\ \sim\ k\left(v+\frac C v\right).
\]
For \emph{any} $n$ when $H=o(R)$, one has $G\sim H$. In fact $G\le H$ for every size.
\end{thm}

For $n/k\to\infty$ and $n\eta/(k\ln R)\to L\in(0,\infty)$ the leading distortion in units of $k$ is $1/L+CL$ below $L=1/\sqrt C$ and $\kappa$ thereafter. Thus with unit sums and $m\to\infty$, $n/\sqrt m\to\infty$, the condition $n\eta/(\sqrt m\ln m)\to\ell>0$ gives
\[
             \begin{cases}
             (1/\ell+\kappa^2\ell)/2,&\ell<1/\kappa,\\
             \kappa,&\ell\ge1/\kappa .
             \end{cases}
\]
In contrast, for $B=1$, $n\to\infty$, $n=o(\sqrt m)$ and $\eta=\alpha\ln n$ with $0<\alpha<1$ and $1/\alpha$ nonintegral, $G\sim n/\lfloor1/\alpha\rfloor$. Indeed one more substitution than $\lfloor1/\alpha\rfloor$ makes the exponential exceed $n$ by an unbounded factor. Continuous optimization would lose the leading constant. When $m,n\to\infty$ and $n\eta\to a$ finite at unit sums the answer instead converges to $\min_{0<x\le1}(e^{ax}+1/x-1)$ by the grid $x=j/n$.

\begin{thm}[All sizes and approximate privacy]\label{all}
For $\eta>0$ put $z=1+m\beta/(e^\eta-1)$ and let $F>0$ solve
\[
                         F\ln(1+F/z)=n\eta/B .
\]
For $\eta=0$ put $F=\sqrt{mn\beta/B}$. Uniformly in all parameters,
\[
 G\asymp\min\{\max(R,m/n,1),\ \max(e^\eta+m\beta,F)\}.
\]
If $n/k\to\infty$, $\eta>0$, $D=\ln(R/z)\to\infty$ and $kD/(n\eta)\to h\in[0,\infty)$, then
\[
             \frac{m}{G k}\ \longrightarrow\ u+C/u,\qquad
                             u=\max\{\sqrt C,h\}.
\]
If the last parameter instead diverges under the same hypotheses then $G/R\to0$.
\end{thm}

The additive term in \eqref{private} has to cover \emph{every event}. This distinction already matters with two replacements. Suppose $B=1$, $n\to\infty$, $n=o(\sqrt m)$, $e^\eta=n^{1/3}$ and $m\beta=n^{2/3}/2$. Following a single possible winner through successive changes bounds $G$ by $(1+o(1))n$. The sharp answer is $(193/240+o(1))n$. Four candidates on the same changed ballot account for the difference. The ratio of the joint bound to the one-name bound is always at least $193/240$ by \eqref{factor}, making the example extremal. Proposition~\ref{finiteentry} gives a finite test for attainable welfare using head counts, worst ranks and reciprocal sums. Section~\ref{many} gives the general bound and its matching regime in Theorem~\ref{apx}.

\begin{thm}[Regulating only gains from deviation]\label{ratio}
Let $R\to\infty$, $n/k\to\infty$ and $n\eta/k\to\infty$. Under the requirement that a single voter's deviation can increase that voter's expected utility to at most $e^\eta$ times its truthful value, the optimal distortion is $(\kappa+o(1))k$. This condition holds against arbitrary other reports and every compatible utility. In particular when also $n\eta/(k\ln R)\to0$, pure privacy forces $G=o(R)$ at the same exponent.
\end{thm}

The last theorem compares different rules. Pure privacy implies the deviation inequality by nonnegativity. The reverse implication would mistake changes any observer can detect for changes the voter can profit from. We make no claim about welfare at arbitrary equilibria.

\subsection{Scope and related work}
The worst-case ordinal welfare objective is classical \cite{ordinal}. The full-information calculation of \cite{cost} supplies the scalar, candidate groups and the single-ballot bound, and \cite{joint} develops the prefix charges further. Varying the known family of symmetric norms normalized at a unit vector differs from varying the scale of that vector itself. Here one lottery faces every allowed assignment of the stakes to the voters. Kahng and Kehne \cite{stakes} study additive distortion with capped totals. Flanigan et al.\ \cite{reweight} explore how to reweight the electorate given information about individual stakes. We need only the bound on their ratio.

Torra \cite[Method 2]{torra} gives the synthetic-vote mixture that assigns probability $(1+t_a)/(m+n)$ at plurality count $t_a$. We use such a mixture for small numbers of replacements. By itself it misses common interests. With $n=\lfloor m^{3/4}\rfloor$ distinct favorites above a common second name and unit sums split equally on the first two names, every mixture of uniform and random dictatorship has welfare fraction at most $1/n+2/m$.

Mohsin et al.\ \cite{mohsin} consider outcome privacy with a common positional utility vector. Hillebrand et al.\ \cite{margins} study the victory margin needed to reproduce a given rule's winner under central or local privacy. Our comparisons use different utilities at the same rankings. Sakaue et al.\ \cite{metric} consider the same ordinal inputs and private winner with metric costs. Our welfare ratios allow an alternative preferred by very few voters to be critical. If $q\sim t\sqrt m$ groups have distinct favorites and only one group concentrates utility on its favorite, a fixed list missing that name at unit sums achieves fraction at most $(t+o(1))/\sqrt m$ when the other rows are flat and groups are balanced in a large electorate. This observation concerns a list taken alone. A mixture may be much better.

We use the first successful name in an order and a finite score iteration from earlier work on additive deviations and total variation \cite{previous}. We give the arguments here and claim no new total variation threshold. The distinctive steps are the simultaneous lower constraints on one modified electorate, a sharp entry price into the iteration that need be paid only once, aggregate control of all additive errors, and the discrete formula outside the transition.

\section{All sizes and budgets}\label{sizes}

\subsection{Two necessary comparisons}

Divide the voters nearly equally among $q=\min(n,m,\lfloor k\rfloor)$ distinct favorites. One has winning probability at most $1/q$. Give its supporters mass $B$ concentrated on it, and give each other voter one unit uniformly. Its group has size at least $n/(2q)$, so the gain is at most $m/q+2q/B=O(\max\{1,R,m/n\})$.

For a second comparison start anywhere. Choose a name of probability at most $1/m$ and put it first on $j$ specified ballots. Pay it $B$ on these ballots and one unit flat elsewhere. Writing $p_a$ for its new probability,
\begin{equation}\label{rows}
                        G\le m p_a+(n-j)/(Bj)
\end{equation}
when applied to an optimal rule. Such a rule exists by compactness and the closed welfare inequalities. Under pure privacy $mp_a\le e^{j\eta}$, proving $G\le H$.

For $G\ge4$ use $j=\lceil2n/(BG)\rceil$. We need $mp_a\ge G/2$. For $j=1$ this gives $G\le2(e^\eta+m\beta)$. Otherwise $j\le4n/(BG)$. At positive exponent iteration gives $G/2\le1+z(e^{\eta j}-1)$, so
\[
                G\ln(1+G/(4z))\le4n\eta/B,\qquad G\le4F .
\]
At zero exponent the bound $G/2\le1+jm\beta$ gives the same conclusion.

\subsection{One replacement and many}

Mix random dictatorship with uniform, using weight
$\lambda=\min\{1/2,n(\beta+(e^\eta-1)/(2m))\}$ on dictatorship. The event change is at most $\lambda/n$ and each nonempty event has probability at least $1/(2m)$. This gives a lower bound on gain by a constant times $\max\{1,\min(m/n,e^\eta+m\beta)\}$. Indeed a uniformly chosen dictator contributes on average at least the benchmark welfare divided by $n$ even counting just that dictator's own utility.

It remains to supply order $\min(R,F)$ whenever that is large. To see the combination, put $P=e^\eta-1+m\beta$. If $P\ge F$ then $F\ge n/B$ for positive exponent by $P=z(e^\eta-1)$ and the defining equation for $F$. The same implication at zero exponent holds when $P>0$ by squaring. Thus when $n\ge k$ and $P$ dominates, the smooth rule below attains order $R$. Conversely $F\ge P$ implies $F\le n/B$, so for $n\le k$ the smooth rule covers $F$ in this case. The two other cases follow from the mixture or the smooth rule directly. The exceptional case $P=F=0$ uses uniform choice.

\subsection{An implicit lottery on a rank interval}

For a rank $r$ use the interval $r,\dots,\min(2r-1,m)$. Given weight $Q>0$, write
\begin{align}
    t(v)&=r^{-2/3}(v+1/r)^{1/3},\nonumber\\
    h_{ic}(x)&=\exp\left(-\sum_{b\text{ earlier}} t(x_b)\right)
                               \left(1-e^{-t(x_c)}\right),
          \qquad x=Q\,\E_i h_i(x).\label{root}
\end{align}
The order here is within the interval, with zero entry for an absent name. $\E_i$ is the row average. These are the probabilities of the first success in an ordered list with independent trials.

\begin{lem}\label{rootlem}
There is a unique nonnegative solution. Along a linear interpolation between two empirical laws differing by one ranking its derivatives obey
\[
     \sum_c x_c\le Q,\qquad \sum_c|\dot x_c|\le6Q/n,\qquad
                 |\dot x_c|\le(9Q/(2n))(x_c+1/r).
\]
The same bounds hold when \eqref{root} uses the entire ranking at this scale $r$.
\end{lem}
\begin{proof}
The right side maps the compact simplex of mass at most $Q$ into itself. At a solution, off-diagonal entries of its derivative are nonpositive and each column sums to a nonnegative number by the probability of some success. The diagonal at coordinate $c$ is at most $x_c/(3(x_c+1/r))$ by $t'/(e^t-1)\le1/(3(v+1/r))$. Hence the matrix norm on $\ell_1$ is at most $2/3$. The implicit function theorem applies on the open domain $x_c>-1/r$. Continue in $Q$ from zero. Each fiber is compact and its points isolated, hence finite. Nearby solutions on the local branches remain nonnegative by the equation, and compactness precludes any additional branches appearing nearby. Thus the number of solutions stays one.

The forcing term when differentiating in the interpolation parameter has norm at most $2Q/n$. Inverting gives the norm bound. Its coordinate $c$ is at most $Q t(x_c)/n\le Q(x_c+1/r)/n$ in absolute value. Earlier hazards contribute at most $x_c\sum|\dot x_b|/3$ because $t'\le1/3$. Move the diagonal term to the left to conclude.
\end{proof}

For a given name $c$ in the interval, consider all rows on which its prefix within the interval, including itself, has $x$-mass below one. Then $x_c<1$, and preceding hazards sum to at most $2^{1/3}$ by concavity. Consequently $h_{ic}\gtrsim r^{-2/3}x_c^{1/3}$ on such rows. By \eqref{root} their fraction among all rows is $O(r^{2/3}/Q)$. A zero coordinate precludes any appearance.

Let $y(v)\ge0$ agree with $v$ for $v\ge a=1/(2r)$. Substitution of $y(x_c)$ loses at most $1/2$ on any interval prefix. Give weight $2d\,y(x_c)$ to each name, with target fraction $d$. Write $P_i(c)$ for the full prefix through $c$. A prefix of mass $d$ covers $d$ times $c$'s utility on that row. In general the uncovered amount is at most $B$ times the shortfall of the prefix mass divided by rank, since the utility is at most $B$ divided by rank. Thus this interval costs at most
\begin{equation}\label{uniform}
                          O(mdB/(Q r^{1/3}))
\end{equation}
in extra uniform mass. Indeed the deficient rows cost at most $dB/r$ each and uniform mass one earns at least $1/m$. For a fixed benchmark the rows from different intervals are disjoint. We may sum both the measures and their compensations. Throughout we choose the uniform compensation from the profile-independent upper bound in each interval and keep it fixed as the rankings vary.

\subsection{Controlling the probability of an event}

For a target $1\le T\le R$ take $d=T/m$ and dyadic intervals starting at $r=1$. Put $Q=BT r^{-1/6}$. The original scaled masses sum to $O(BT^2/m)=O(1)$, and \eqref{uniform} sums to $O(1)$. For $L\ge1$ use one of two extensions below $a$,
\[
             y(v)=a e^{L(v/a-1)}
              \qquad\hbox{or}\qquad
             y(v)=a\,\frac{e^{Lv/a}-1}{e^L-1}.
\]
The first adds at most $ma e^{-L}$ before scaling on each interval by convexity, and the second adds nothing. We choose $L$ with $T e^{-L}=O(1)$ when using the first. Add a further unit of uniform mass and normalize by the actual total, which lies between one and a constant.

For the first extension Lemma~\ref{rootlem} bounds the absolute log derivative by $O(LQ/n)$ everywhere it exists, on both branches. Thus the normalized rule is pure private at exponent $O(LBT/n)$. All paths here are absolutely continuous. For the second extension the derivative on the lower branch is $L(y/a+1/(e^L-1))$. The coordinate derivative bound controls the term proportional to $y$, and the \emph{sum} bound controls the additive term across an entire event. Summing all intervals, every event in the unnormalized measure $Y$ satisfies
\[
 |\dot Y(S)|\le C_0 LBT\,Y(S)/n+C_0 d LBT/(n(e^L-1)).
\]
Apply this also to the total, differentiate the normalized probabilities and integrate in either direction. For an absolute $C_1$ the result is
\begin{equation}\label{ramp}
       p'(S)\le e^b p(S)+(e^b-1)d/(e^L-1),\qquad b=C_1 LBT/n .
\end{equation}
With the identity throughout we instead obtain total variation $O(BT^2/(mn))$ directly from Lemma~\ref{rootlem}.

Choose $T$ a sufficiently small constant times $\min(R,F)$, assuming this minimum large.
\begin{itemize}
\item At $\eta=0$ use total variation. If $\eta>0$ and $F/z<2$, then $F^2\lesssim n\eta z/B$. Bounded $z$ gives bounded $F$, otherwise $\eta z\le2m\beta$ for $z\ge2$ and total variation suffices again.
\item For $F/z\ge2$, $z<2$, take the first extension with $L=\ln(1+T)$. The exponent is at most $\eta$ by the equation for $F$.
\item For $F/z\ge2$, $z\ge2$, take the second with $L=\ln(1+F/z)$. Then $b\le\eta$ and $d/(e^L-1)\le z/(2m)\le\beta/(e^\eta-1)$ in \eqref{ramp}.
\end{itemize}
This proves the order claim of Theorem~\ref{all}.

\section{The discrete regime}\label{discrete}
\subsection{A finite count rule}\label{count}
The following explicit version uses only the first $J$ names, with $1\le J\le m$. Fix $x\ge1$ and
\[
        1\le H_x\le\min_{1\le j\le n}\{x^j+(n-j)/(Bj)\}.
\]
Write $y(j)=\min(H_x,x^j)$ and let $j_b$ count the appearances of name $b$ among those $J$ positions. Give each name weight $y(j_b)+l$, with $l=H_x/(J+1)$, then normalize by the sum $Z$. This guarantees fraction $H_x/Z$ on that profile. Each event probability can change by a factor at most
\[
                    x\big(1+J(x-1)H_x/m\big).
\]
Indeed for a true benchmark $b$, let $S$ be the total of all voter budgets and $U_b$ its total utility on rows displaying $b$ in the head. As $U_b/S\le Bj_b/(Bj_b+n-j_b)$,
\[
                 (H_x-y(j_b)+1)U_b\le S .
\]
For $j_b=0$ the left side is zero. Thus the unit baseline on each name together with the excess $y(j_b)-1$ on $b$ pays the early rows. The remaining utility of $b$ multiplied by $H_x$ is at most $l S$, paid by the additional baseline. For privacy every raw weight changes by a factor at most $x$ and at most $J$ coordinates decrease, each by at most $(x-1)H_x$. Use $Z\ge m$. More explicitly $Z\le m(1+l)+Jn\max_{1\le j\le n}(y(j)-1)/j$ by counting appearances. We next save the extra baseline on late ranks to reach the sharp constant.

\subsection{An equivalent at every sparse scale}

We prove the second claim of Theorem~\ref{pure}. Assume pure privacy and $H=o(R)$. We have seen the exact upper bound $G\le H$. Here we can afford to count a voter's first $J$ names equally for any fixed $J$. We will use the privacy budget on how often each name occurs there. For clarity put $H'=H+1/B=\min_j(e^{j\eta}+n/(Bj))$. If $\eta=0$ uniform is optimal. Otherwise at a minimizing $j$, $j\ge n/(BH')$ and $e^{j\eta}\le H'$, giving
\begin{equation}\label{heta}
                            \eta\le BH'\ln H'/n.
\end{equation}

Fix small $\xi>0$, put $T=(1-\xi)H$, $\eta'=(1-m^{-1/4})\eta$ and let $j_b$ be the number of appearances of $b$ among the first $J$ positions. Give $b$ unnormalized weight
\[
                y_b/m,\qquad y_b=\min\{H,e^{\eta'j_b}\}.
\]
This includes a uniform reserve of mass one. By the chord of the exponential up to $\ln H'$ and the cap afterwards, $y_b-1\le H'\eta j_b/\ln H'$. The excess weight therefore totals $O(JB(H')^2/m)=o(1)$ by \eqref{heta}. Also for $j_b>0$,
\[
                      T\le (1-\xi/2)(y_b+(n-j_b)/(Bj_b))
\]
for all sufficiently large $m$. Indeed truncation at $H$ preserves the original inequality for $H$ and reducing the exponent decreases the truncated term by at most a factor $\exp(-m^{-1/4}\ln H)=1-o(1)$ in the lower bound.

Write $S$ for the sum of all utility totals and $U_b$ for the sum of $b$'s utilities on rows with $b$ in the head. Then $U_b/S\le Bj_b/(Bj_b+n-j_b)$. The last display implies
\[
                      (T-y_b+1) U_b\le(1-\xi/2)S ,
\]
also true for $j_b=0$. Thus the purchase in excess of uniform together with $1-\xi/2$ of the reserve covers the head contribution to fraction $T/m$. When $H$ stays bounded, choose fixed $J\ge 2\sup H/\xi$ so the rest of the reserve pays all later ranks directly, since the total later utility of $b$ is at most $S/J$.

When $H\to\infty$, pass to subsequences. If $n/(BH)\to0$ then $e^\eta\sim H$ by $j=1$. Random dictatorship with weight $n(e^\eta-1)/(m+n(e^\eta-1))$ and uniform otherwise is pure private at exponent $\eta$ and gives gain at least $(1-o(1))H$ since $nH/m=o(1)$. Otherwise we may take $n/(BH)\ge a_0>0$. Using $j=\lceil2n/(BH)\rceil$ in the minimum gives $e^{j\eta}\ge H/2$, hence $\eta\gtrsim_{a_0} BH\ln H/n$. Add the first extension of Section~\ref{sizes} on intervals starting at $J+1$ and doubling, with $Q=BT r^{-1/6}$, $L=\ln(1+T)$ and $d=T/m$. Its scaled mass is $O((BT^2/m)J^{-1/6}+J^{-1})$ including the floors. Compensation costs $O(J^{-1/6})$ by \eqref{uniform}. The absolute log derivatives are $O(LBT J^{-1/6}/n)\le\eta/2$ for sufficiently large fixed $J$. The total mass derivative is $O(dLBT/n)=O_{a_0}(\eta H/m)$ by the slope bound $L$ and the sum bound of Lemma~\ref{rootlem}.

For the head, interpolate one changed ballot linearly. At most $2J$ counts change at speeds at most one. Log derivatives of individual weights are bounded in modulus by $\eta'$ and the total mass derivative by $2J\eta H/m$. The total normalizer is at least one. Its log derivative is $o(m^{-1/4}\eta)$ since $H=o(R)$ and $R\le\sqrt m$. Thus every normalized output respects pure privacy at $\eta$. The achieved gain is at least $T/(1+o(1)+O(J^{-1/6}))$. Let $J$ tend to infinity and then $\xi$ to zero. Subsequences with bounded or diverging $H$ exhaust the possibilities.

\section{One ballot with many possible winners}\label{many}

Changing $j$ ballots does not test the entire privacy constraint. A fixed first ballot can belong to many different paths of length $j$. Its additive privacy allowance has to serve them \emph{together}. We isolate a finite bound that accounts for this and prove that it is sharp in the sparse logarithmic regime.

Put $x=e^\eta$, $N=n/B$, $P_i=x^i+m\beta\sum_{t=0}^{i-1}x^t$ and
\[
    H_*=\min_{1\le j\le n}\{P_j+(n-j)/(Bj)\},\qquad
    W_j=x^j+m\beta\sum_{t=0}^{j-2}x^t+2x+m\beta .
\]
Let $Q_*$ be the largest $0\le q\le H_*$ satisfying for every $2\le j\le n$
\begin{equation}\label{jointq}
      \sum_{r=1}^m \left(q-\frac{n-j}{B(j-1+1/r)}-W_j\right)_+
                                            \le m\beta x^{j-1}.
\end{equation}
The edit counts $i,j$ are integers throughout. With $n=1$ there is no joint test and $Q_*=H_*$. These are piecewise linear tests in one unknown. The term $2x+m\beta$ in $W_j$ is a convenient allowance for names preceding the tested one.

\begin{thm}\label{apx}
At all sizes $G\le Q_*$. If $\eta>0$, $H_*=o(R)$ and $H_*/z\to\infty$, then $G\sim Q_*$.
\end{thm}

\subsection{A finite comparison with many completions}

Iteration from \eqref{rows} gives $G\le H_*$. Fix a baseline profile. Replace its first row with a uniform random ranking $A$, and write $p^1$ for the resulting lottery. For any fixed set of positions, the corresponding set of names has expected baseline probability equal to its cardinality divided by $m$. Apply \eqref{private} given each realized ranking, then average. Choosing precisely the positions with positive excess proves
\begin{equation}\label{excess}
               \sum_{r=1}^m \left(m\E p^1(A_r)-x\right)_+\le m\beta .
\end{equation}
Here $A_r$ denotes the name in position $r$.

Fix $r$ and complete the path by replacing $j-1$ more rows by ballots putting $A_r$ first, depending on $A$ only via $A_r$. Denote this final lottery by $p_*$. Iteration yields
\[
       m\E p_*(A_r)\le mx^{j-1}\E p^1(A_r)+m\beta\sum_{t=0}^{j-2}x^t.
\]
Now put the first edit last. Before it, conditional on $A_r$, the $r-1$ earlier names are a uniform subset of the other $m-1$ and independent of this intermediate lottery. Thus with $S_r$ the set of earlier names,
\[
                m\E p_*(S_r)\le mx(r-1)/(m-1)+m\beta.
\]
Pay $B$ uniformly through rank $r$ on the first row, $B$ on $A_r$ on the other changed rows, and one unit flat elsewhere. The benchmark is at least $B(j-1+1/r)$ in sum welfare. Consequently
\[
        G\le\frac{n-j}{B(j-1+1/r)}
                  +m\E p_*(A_r)+\frac{m\E p_*(S_r)}{r(j-1)+1}.
\]
The last term is at most $2x+m\beta$ for $j\ge2$. Combine with \eqref{excess} to obtain \eqref{jointq}. The final lotteries differed with $r$, but the first lottery in all inequalities was the same function of $A$.

\subsection{How large can the difference be?}

Suppose $N\to\infty$, $N=o(R)$, $x\to\infty$. For a fixed \emph{integer} $l\ge2$ suppose
\begin{equation}\label{powers}
           x^l/N\to w,\qquad m\beta x^{l-1}/N\to a,\qquad
                              0<w+a<\infty .
\end{equation}
Then
\begin{equation}\label{jointlimit}
       \frac{G}{N}\ \longrightarrow\
       c_*=\max\left\{0\le c\le\frac1{l-1}:
                    \sum_{r\ge1}(c-b_r-w)_+\le a\right\},
                \qquad b_r=\frac1{l-1+1/r}.
\end{equation}
Indeed $H_*/N\le 1/(l-1)+o(1)$ by $j=l-1$. In \eqref{jointq} use $j=l$, divide by $N$ and take any fixed partial sum before passing to the limit. This bounds $\limsup Q_*/N$ by $c_*$. The matching construction follows below.

For instance take $B=1$, $n\to\infty$, $n=o(\sqrt m)$, $x=n^{1/3}$ and $m\beta=n/(2x)$. Now $H_*\sim n$ by the first two terms of the minimum, with all later terms much larger. In \eqref{powers} we have $l=2$, $w=0$, $a=1/2$. The first four ranks matter, since
\[
   4c_*-\left(\frac12+\frac23+\frac34+\frac45\right)=\frac12,\qquad
                         \frac45<c_*=\frac{193}{240}<\frac56 .
\]
Thus the one-name bound overstates the attainable gain by a fixed fraction of $n$. The loss comes from four different potential completions of one initial edit.

\subsection{The largest possible loss from sharing}

The example is extremal. Indeed at \emph{every} finite size,
\begin{equation}\label{factor}
                \frac{193}{240} H_*\le Q_*\le H_* .
\end{equation}
Consequently in the asymptotic regime of Theorem~\ref{apx} the least possible limiting ratio $G/H_*$ is $193/240$.

Write $\gamma=193/240$. Fix $j\ge2$, put $d=j-1$, $A=(n-j)/B$, $u=H_*-W_j$ and $c_r=Ar/(rd+1)$. The terms $j$ and $j-1$ of the minimum give
\[
                   u-c_1\le m\beta x^{j-1},\qquad du\le A .
\]
For the second inequality use $W_j\ge P_{j-1}+1/(Bd)$, since $x\ge1$ and $B\ge1$. The charges $c_r$ are nondecreasing, so if $\gamma H_*-W_j\le c_1$ no rank contributes. Otherwise $u>0$. We have
\[
        \gamma H_*-W_j\le \gamma u,\qquad
        c_r\ge \frac{rd}{rd+1}u\ge\frac r{r+1}u .
\]
All ranks from five onward then cost zero. Ranks two through four together cost at most
\[
   u\left(\gamma-\frac23+\gamma-\frac34+\gamma-\frac45\right)
      =(1-\gamma)u .
\]
Together with the first charge at most $\gamma u-c_1$, this proves \eqref{jointq} at $\gamma H_*$ for every $j$. This is a comparison of two finite upper bounds. Achievability at the stated scale still requires the construction below.

\subsection{A bounded number of edits}

We construct a matching rule for \eqref{powers}. For $0<c<c'<c_*$ take $T=cN$, $d=T/m$, a fixed large head length $J$, and $x'=(1-\delta)x$ for small fixed $\delta>0$. Choose $a_r\ge0$ for $1\le r\le J$ with
\[
    (1-\delta)^l w+(1-\delta)^{l-1}a_r\ge(c'-b_r)_+.
\]
For $a>0$ take all $a_r>0$ with sum strictly below $a$. This is possible by first aiming at a point strictly between $c'$ and $c_*$ and using the slack. For $a=0$ take all $a_r=0$ and use $c'<1/l+w$.

Let $s_r=x'+Na_r/x^{l-1}$. If a name occurs $j\ge1$ times in the head at positions $r_1,\ldots,r_j$, give it weight $y/m$ where
\[
                 y=\min\{1+T,(x')^{j-1}\min_i s_{r_i}\}.
\]
Use $y=1$ if absent. Seed ratios are bounded for fixed $J$, since either $w>0$ or all $a_r>0$. Writing $K=\max_r s_r/\min_r s_r$, adding an occurrence to a positive count multiplies the uncapped weight by a factor in $[x'/K,x']$. Thus deletion cannot increase it for all large sizes. Capping preserves monotonicity and the upper factor. A rank change at fixed count costs at most a bounded factor. Against every event the only additive expense is for new names, which occupy distinct positions on the changed ballot. It is at most $N\sum_{r\le J} a_r/(mx^{l-1})$, either zero or at most $(1-\delta_1)\beta$ for some $\delta_1>0$. The entire measure has mass between one and $1+JnT/m=1+o(1)$.

The unit reserve earns at least $n/m$ in sum welfare. For a name occurring at most $l-1$ times the early part of its utility times $T$ costs at most $c(l-1)n<n$. At exactly $l$ occurrences with worst rank $r$, its head utility is at most $B(l-1+1/r)$. Its excess $y-1$ is at least $N\min\{c,(c'-b_r)_+\}-o(N)$. Thus the remaining cost is at most $n$ for all large sizes. At more than $l$ occurrences the weight saturates since $(x')^{l-1}\min_r s_r/N$ stays bounded below and $x'\to\infty$.

For later ranks append the measures and fixed compensations of Section~\ref{sizes} beginning at $J+1$, with interval parameter $BT r^{-1/6}$ and ramp parameter $L=(l+1)\ln x$. If $w>0$ use the first extension. Then $T e^{-L}=o(1)$. Otherwise use the second. The compensation is $O_c(J^{-1/6})$ and the remaining mass is $O_c(BT^2/m)+o(1)=o(1)$. The total is therefore a profile-independent number at least one plus a uniformly vanishing error. As in the proof of \eqref{ramp}, before normalization the relative exponent on the late measure is $b=O_c(J^{-1/6} L)$, retaining the geometric factor in both derivative bounds. Take $J$ sufficiently large that $b\le\frac12\ln x$. In the second case the additive expense is at most
\[
      (e^b-1)d/(e^L-1)=O_c(Nx^{-l-1/2}/m)=o(\beta),
\]
since then $a>0$. The first case has no additive expense. Combining these raw measures thus costs at most factor $x'$ and additive $\beta$. Normalization changes the factor by at most $1+o(1)$ and cannot increase the additive expense. The gain is at least $T/(1+O_c(J^{-1/6})+o(1))$. Take $J$ arbitrarily large, then $c\uparrow c_*$. This proves \eqref{jointlimit}.

\subsection{Completing the equivalence}

Suppose now only the hypotheses of Theorem~\ref{apx}. In particular $H_*\to\infty$. Pass to subsequences on which $N/H_*$ has a limit in $[0,\infty]$.

\para{Limit zero}
Here $P_1\sim H_*$ by monotonicity and $j=1$. Mix uniform and dictatorship with weight $\lambda=n(P_1-1)/(m+n(x-1))$ on dictatorship. It is $o(1)$ since $nH_*/m=NH_*/R^2=o(1)$. Every nonempty event has probability at least $(1-\lambda)/m$ and change at most $\lambda/n=\beta+(x-1)(1-\lambda)/m$. The gain is at least $m\lambda/n\sim H_*$.

\para{Positive finite limit}
Here $N\to\infty$ and $N=o(R)$. Some fixed $i$ has $P_i\ge H_*/2$ eventually, by taking $i>2\lim N/H_*$. Since $P_i=1+z(x^i-1)$, we have $x\to\infty$. Pass to further subsequences so the limits of the two terms $x^j/N$ and $m\beta x^{j-1}/N$ exist in the extended positive half-line for all $1\le j\le i$. Let $l$ be the first index at which their sum has positive limit. If $l\ge2$ and this limit is finite we have already proved the required equivalent by \eqref{jointlimit}.

If $l\ge2$ and the limit is infinite, $H_*/N\to1/(l-1)$ by the minimum. Take $c<1/(l-1)$ positive in the preceding construction and use identical seeds $s_r=x'+m\beta/(2J)$. Now every weight saturates at $l$ occurrences. Fewer appearances cost less than $n$ from the reserve as before. The additive expense at entry is at most $\beta/2$. Use the first late extension when $\lim x^l/N>0$ and the second otherwise. All the same late estimates hold because in the second case $m\beta x^{l-1}/N\to\infty$. This recovers $H_*$.

If $l=1$ then $P_1\le H_*$, so $P_1/N\to p\in(0,\infty)$ and $H_*/N\to1+p$ since $P_2/N\to\infty$. Fix $0<c<1+p$. Give the top seed $x'+(1-2\delta)m\beta$ and the others $x'+\delta m\beta/J$, with $\delta>0$ sufficiently small. At two appearances every weight saturates. With a single appearance, use the \emph{favorite of that row} to pay the head utility, even if the benchmark name was ranked lower. The favorite has excess at least $N\min\{c,(1-2\delta)p\}-o(N)$ and its utility is at least the benchmark's. Thus the remaining cost is below $n$ by $c<1+(1-2\delta)p$. Use the first late extension if $\lim x/N>0$, and the second otherwise, when $m\beta/N\to p$. With $l=1$ the previous late estimates apply.

\para{Infinite limit}
Put $D_*=\ln(H_*/z)\to\infty$. Then
\[
                    N\eta/(H_*D_*)\to1,\qquad \eta=o(D_*).
\]
Indeed a minimizer $j$ has $j\ge N/(H_*+1/B)$ and $P_j\le H_*$. Conversely use $j=\lceil(1+\xi)N/H_*\rceil$ in the minimum, for any fixed $\xi>0$. It forces $P_j\ge H_*\xi/(1+\xi)$. Substitute the exponential formula and let $\xi\downarrow0$.

Choose $0<\xi<1/2$, $T=(1-\xi)H_*$, $d=T/m$, and $0<\delta<1$ with $(1-\delta)(1+\xi/2)>1$. For a fixed large $J$ put
\[
 x'=e^{(1-\delta)\eta},\qquad
 z'=1+\frac{m\beta}{2J(x'-1)},\qquad
 y(j)=1+\min\{T,z'((x')^j-1)\}.
\]
Give weight $y(j)/m$ to a name with $j$ appearances in the head. Here $z'\ge z/(2J)$ and $z'/z\le e^{\delta\eta}/(1-\delta)$ by integration of the exponentials. Hence $\ln(1+T/z')\sim D_*$. For $j\le(1+\xi/2)N/H_*$ we have $TBj<n$. For larger $j$ the weight saturates by the choice of $\delta$. This pays the head from the reserve and the excess. The chord up to saturation gives
\[
        y(j)-1\le Tj\ln x'/\ln(1+T/z'),
\]
so total excess mass is $O_J(BH_*^2/m)=o(1)$. At most $J$ counts increase, and $y(j+1)\le x'y(j)+m\beta/(2J)$. The raw measure costs factor $x'$ and additive $\beta/2$. Its total mass changes by $O_J(\eta H_*/m)$ since the capped derivative in $j$ is at most $(T+z')\ln x'$.

Append the same late intervals with parameter $BT r^{-1/6}$ and $L=2D_*$, first extension for $z<2$ and second otherwise. The mass beyond the fixed compensations is $o(1)$, using $T e^{-L}=o(1)$ in the first case. The relative exponent is $O(J^{-1/6}\eta)$, at most $(1-\delta)\eta$ for large $J$. In the second case the additive expense is bounded by
\[
        (x-1)d/(e^L-1)=o((x-1)z/m)=o(\beta).
\]
The total mass change is $O(d LBT/n)=O(\eta H_*/m)$ by the bounded slopes and Lemma~\ref{rootlem}. Thus the normalizer has log change $o(\eta)$ and is at least one. The normalized rule satisfies \eqref{private} and realizes $T/(1+O(J^{-1/6})+o(1))$. This proves $G\sim H_*$ in the last case and completes Theorem~\ref{apx}.

\section{The leading coefficient}\label{price}

Suppose $n/k\to\infty$, $D=\ln(R/z)\to\infty$ and $kD/(n\eta)\to h$ as in Theorem~\ref{all}. We work in units of welfare share $c/k$. The claimed largest limiting $c$ is
\begin{equation}\label{A}
 A(h)=\frac1{u+C/u},\qquad u=\max(\sqrt C,h)
\end{equation}
with $A(\infty)=0$.

\subsection{Two constraints at the same profile}

Let $C_r$ be the optimum in the definition of $C$ on $r$ positions, with optimizer $x$. We recall the calculation in \cite{cost}. With remaining mass $b$, a term at $j$ is at most $(b^2-(b-x_j)^2)/(2j)$, so a continuation after $j$ is worth at most the squared remainder divided by $2(j+1)$. It is homogeneous of degree two. Maximizing $x(b-x)/j+c'(b-x)^2$ with $c'\le1/(2(j+1))$ uses positive $x<b$ for $b>0$. Thus the optimizer is interior. Differentiation and then scaling all entries give
\begin{equation}\label{D}
    D_i=\sum_{j\ge i} x_j/j=(1-X_i)/i,\qquad
    D_1=2C_r,\quad \sum_i x_i D_i=C_r,\qquad C_r\uparrow C.
\end{equation}

Fix $s>0$. Use disjoint groups of $K_i=\lceil s k D_i\rceil$ members and a pool of $f=m-O_r(k)$ others. Every row lists a member from each group in turn, then all pool names, then all remaining group members. Balance each group's appearances to within one by cycling. Some pool member $a$ has initial probability at most $1/f$. For $0<t<h$ change $j=\lfloor t n/k\rfloor$ rows to put $a$ first, other pool names next, then group names. Now
\[
       p_a\le e^{j\eta}(1/f+\beta/(e^\eta-1))=o(1/k)
\]
because $j\eta\le(t/h+o(1))D$ with $t/\infty=0$. If $h=0$ use no changes and $t=0$.

Suppose the share is at least $c/k$ and let $U$ be the new lottery's pool mass. On changed rows pay $B$ to $a$. On others pay one unit uniformly through the last pool name. This gives benchmark at least $Bj/n$ and lottery welfare at most
\[
           B(j/n)p_a+U/f+O_r(1/(kf)).
\]
The final term uses the original balanced group frequencies. Since $k^2=mB$, this implies $U\ge ct-o(1)$.

On this \emph{same} changed profile test every member of group $i$ with weight $x_i$. When displayed at $i$ on an unchanged row, pay $B$ uniformly through that position. Otherwise pay one unit uniformly through the last pool name. By \eqref{D} the sum of weighted benchmark utilities is at least $(1-j/n)2BC_r$. A pool name earns at most $\sum_i K_i x_i/f=(s C_r+o(1))B/k$. A member of group $i$ earns at most
\[
       (1/K_i+1/n)\left(BD_i+\sum_l K_l x_l/f\right)
                         \le(1/s+o(1))B/k .
\]
Here $1/n=o(1/k)$. Therefore
\begin{equation}\label{dual}
              2C_r c\le U s C_r+(1-U)/s+o(1),
                      \qquad U\ge ct-o(1).
\end{equation}
The choice $s=1/\sqrt{C_r}$ gives the unrestricted upper bound on share. If $ct>1/2$, necessarily $ct\le1$. For every $s<1/\sqrt{C_r}$ the first right side decreases in $U$, so we may substitute $ct$ in the limit, even though $U$ may depend on $s$. Minimizing at $s=\sqrt{(1-ct)/(C_r ct)}$ gives $C_r c^2\le ct(1-ct)$, allowing $ct=1$ by a limit. Send $r\to\infty$ and $t\uparrow h$. For $h>\sqrt C$ the case $ch\le1/2$ gives $c\le1/(2h)\le A(h)$ directly. When $h=\infty$ the inequality $ct\le1$ for every fixed $t$ suffices. This proves the upper bound \eqref{A}.

\subsection{A private initial weight}

For finite $h$ take $0<c<A(h)$. There are positive $\theta,U$ with
\begin{equation}\label{slack}
                \theta+U<1,\qquad C c^2/\theta<U,\qquad hc<U .
\end{equation}
Indeed minimize $U+C c^2/U$ on $U\ge hc$ and use strict slack. Choose fixed $h<H_0<H_1<H_2<U/c$. Set $d=c/k$ and reserve uniform mass $U$. We will spend the leading privacy cost when a name enters the computation. Later changes in its \emph{multiplier} will be cheaper.

For ranks beyond a fixed large $J$ use Section~\ref{sizes} with intervals starting at $J+1$ and doubling, $Q=k r^{-1/6}$ and extension parameter $L=2D$. Use the first extension for $z<2$ and the second otherwise. Total scaled mass including uniform compensation is $O_c(J^{-1/6})$ by \eqref{uniform}, since $R e^{-2D}=O(1)$ when $z<2$. For the unnormalized late measure $Y_0$,
\begin{equation}\label{late}
 |\dot Y_0(S)|\le O_c(J^{-1/6})\,\frac{kD}{n}Y_0(S)
                 +\ind_{\{z\ge2\}} O_c(D e^{-2D}/n).
\end{equation}
The additive term uses the sum bound on the derivative of the root. The full vector has derivative in 1-norm $O_c(D/n)$ by the ramp slopes. Take $J$ so the mass uses less than half the slack in \eqref{slack}, and the relative coefficient in \eqref{late} is at most $kD/(nH_0)$.

Write $g_{ib}$ for reciprocal rank through position $J$, zero later, and $w_b=k\E_i g_{ib}$. Along a replacement path,
\[
   |\dot w_b|\le k/n,\qquad \sum_b|\dot w_b|\le 2 k\sum_{j\le J}(1/j)/n.
\]
Put $L_0=D/H_0$. Fix $K_0>2H_2/(H_2-H_1)$. For $0\le w\le H_1$ let
\[
      \varphi(w)=\frac{K_0}{L_0}
            \left(e^{L_0(w-H_1)}-\ind_{\{z\ge2\}} e^{-L_0H_1}\right).
\]
Connect linearly to $\varphi(H_2)=H_2$ and continue by the identity. For large $m$ the function is nonnegative with bounded derivative and
\[
       |\varphi'|\le L_0\varphi + K_0 e^{-L_0H_1}\ind_{\{z\ge2\}} .
\]
Indeed at the start of the linear segment $L_0\varphi$ tends to $K_0$, larger than its slope. Ending the exponential at height of order $1/L_0$ keeps the ordinary derivative bounded.

Use initial weights $b_a=\varphi(w_a)/k$. Their mass is bounded since $\sum_a w_a/k=\sum_{j\le J}1/j$ and $R\varphi(0)=o(1)$ for $z<2$, zero otherwise. Their derivative has 1-norm $O(1/n)$, and
\begin{equation}\label{seed}
 |\dot b_a|\le\frac{kD}{H_0n} b_a+r_a,\qquad r_a\ge0,\qquad
      \sum_a r_a=\ind_{\{z\ge2\}}O(e^{-L_0H_1}/n).
\end{equation}

\subsection{A bounded number of updates}

Use $Z=c b/B_0$ for fixed $B_0>H_2$ large enough that this mass fits in the remaining slack. It covers $d$ on every name with $w_a\ge B_0$. Adjoin a dummy of initial weight one to $b$ and normalize the augmented vector to $q_1$. For a fixed number $N$ of steps put
\[
 y_t=Z+\theta q_t,\qquad
 v_{ta}= k^2 \E_i g_{ia}\pos{d-y_t(P_i(a))},\qquad
 q_{t+1,a}=q_{ta} e^{\lambda v_{ta}}/Z_t ,
\]
where $Z_t$ normalizes, the dummy has zero score, and prefixes include $a$ and ignore the dummy. Then $0\le v\le K=c B_0$. For every measure $y$ the row inequality is
\begin{equation}\label{row}
         k^2\sum_a y_a g_{ia}\pos{d-y(P_i(a))}\le C c^2 .
\end{equation}
Indeed truncate the successive weights $y_a/d$ at the remaining part of one and apply the scalar criterion. The terms on and after reaching one vanish. Thus $q_t\cdot v_t\le Cc^2/\theta$, and by the chord of the exponential
\[
            \ln Z_t\le \lambda
                  \frac{e^{\lambda K}-1}{\lambda K}\frac{Cc^2}\theta .
\]
Each name with $w_a\le H_2$ has score at most $cH_2<U$. Every other name starts with probability at least a fixed multiple of $1/k$. Once $q_{ta}\ge d/\theta$ the score vanishes, so the final to initial probability ratio is bounded by a constant independent of $N$, using the one-step factor $e^{\lambda K}$. Compare logs. Choosing fixed $\lambda>0$ sufficiently small and then $N$ sufficiently large makes every mean score at most $U$ by \eqref{slack}. By convexity the average measure has head shortfall at most $BU/k^2=U/m$ per name. Send dummy mass to uniform. Combine with the reserved uniform mass and late purchases and normalize. The total before normalization lies in $[U,1]$, giving share at least $d$.

\subsection{Privacy of the updates}

We supply the estimates needed to avoid charging the leading log factor at each step. Constants can depend on all fixed choices. Along a replacement path all functions are absolutely continuous. Inductively $\|\dot q_t\|_1,\|\dot y_t\|_1=O(1/n)$ and
\begin{equation}\label{velocity}
              \max_a|\dot v_{ta}|=O(k/n),\qquad
                    \sum_a q_{ta}|\dot v_{ta}|=O(1/n).
\end{equation}
For the first estimate the changing row weights contribute at most $k^2d/n$. In the prefix derivative term, $k^2\E_i g_{ia}\le B_0 k$ on a nonzero coordinate derivative of the shortfall since larger scores $w_a$ are covered by $Z$. For the second estimate the changed row costs at most $2Cc^2/(\theta n)$ by \eqref{row}. For fixed coordinate $j$ the absolute column multiplying $\dot y_{tj}$ after weighting by $q_t$ costs at most
\[
  k^2 \E_i\sum_{a:j\in P_i(a)}
    q_{ta} g_{ia}\ind_{\{y_t(P_i(a))<d\}}
        \le (k^2d/\theta)\E_i g_{ij}\le cB_0/\theta
\]
for a nonzero column. Indeed on each row the active prefixes are nested, $g$ decreases, and $q_t$ on their union totals at most $d/\theta$. A nonzero column requires $w_j<B_0$. At the boundary of a positive part its derivative is zero almost everywhere on the equality set. Differentiating the update, bounded exponentials and the second estimate give $\dot Z_t=O(1/n)$ and the next norm bound. The initial bounds follow from the seed estimates and the dummy.

Each real coordinate of $q_t$ equals its initial unnormalized seed times a bounded positive multiplier with absolute log derivative $O(k/n)$. Use this identity even for zero seeds. Apply \eqref{seed} to these products, to $Z$, and separately use the log derivative of the dummy multiplier. The resulting coefficient on total head mass in an event is $(k/n)(D/H_0+O(1))$, with summed remainder $\ind_{\{z\ge2\}}O(e^{-L_0H_1}/n)$. Averaging does not multiply the relative coefficient. The derivative of the final mass normalizer is $O(D/n)$ by the norm bounds, and its value is at least $U$.

Combining with \eqref{late}, the final event probabilities satisfy
\[
 |\dot p(S)|\le b_* p(S)+\ind_{\{z\ge2\}} o(D e^{-D}/n),
           \qquad b_*=(kD/n)(1/H_0+o(1))\le\eta .
\]
Here $H_1>H_0>h$. For $z\ge2$ divide the remainder by $b_*$ to obtain $o(e^{-D}/k)=o(z/m)$, at most $(z-1)/m=\beta/(e^\eta-1)$. Integration gives \eqref{private}. This proves Theorem~\ref{all}.

\subsection{Combining the regimes}

For pure privacy $D=\ln R$. Suppose $n/k\to\infty$ and pass to a subsequence with $k\ln R/(n\eta)\to h$ allowing infinity. If $0<h<\infty$, then $H/R\to1/h$. Indeed, for $0<t<h$ use $j=\lfloor t n/k\rfloor$ to give a limiting upper bound $1/t$, since $e^{j\eta}=o(R)$. For $t>h$, larger $j\ge t n/k$ have exponential term $\gg R$ with diverging ratio, while smaller $j$ give at least $1/t-o(1)$ after division by $R$. For $h=0$ the latter argument gives $H/R\to\infty$. For $h=\infty$ the former gives $H=o(R)$, also if $\eta=0$. Now \eqref{A} proves Theorem~\ref{pure} for finite $h$, and Section~\ref{discrete} proves it for infinite $h$.

\section{When the voter must benefit}\label{incentives}

We now prove Theorem~\ref{ratio}. For any realized ranking it suffices to check the probability of every true prefix in the direction of a deviation. Nonnegative decreasing utilities are nonnegative combinations of prefix indicators. All other reports are arbitrary and fixed.

Take any fixed $0<c<1/\kappa$, $d=c/k$, $\theta=1/2$ and $Cc^2/\theta<U<1/2$. Keep the head notation of Section~\ref{price}. Use the \emph{linear} seed $b_a=\E_i g_{ia}=w_a/k$, the same $Z=c b/B_0$ and dummy, and the same scores $v_{ta}$. In the exponential updates use $\pos{v_{ta}-\xi}$ for fixed $0<\xi<U-Cc^2/\theta$. The normalizer bound holds unchanged. Every name with $w_a>\xi/c$ starts with probability bounded below by a fixed multiple of $1/k$ and has bounded log growth. Comparing logs as before bounds its average \emph{original} score by the previous updating bound plus $\xi$. Every other name has original score at most $\xi$. Small fixed step length and sufficiently many fixed updates therefore give shortfall at most $U/m$ as before.

The derivative estimates \eqref{velocity} still hold, since the linear seed has bounded total mass and derivative of order $1/n$ in 1-norm, and positive-part clipping does not enlarge absolute derivatives. Each normalizer has log derivative $O(1/n)$. Let $P$ be any true prefix of the deviating voter.

\begin{itemize}
\item If $P$ contains a name with original $w_a>\xi/c$, the head already gives $P$ mass at least $\xi/(k B_0)$ from $Z$. The head's absolute change is $O(1/n)$, so the factor is at most $\exp(O(k/n))$.
\item Otherwise every coordinate in $P$ has zero clipped score at every original step. After the deviation the clipped scores on $P$ are at most $O(k/n)$ by \eqref{velocity}. Hence the products of their unnormalized exponential multipliers through each step lie between one and $\exp(O(k/n))$. The initial seed sum over a true prefix cannot increase, since the voter's positional weights are decreasing and the initial normalization is constant. At the original profile the multipliers on the prefix are identical in every step. Including the changes in subsequent normalizers gives $q'_t(P)\le\exp(O(k/n))q_t(P)$, even at zero mass. The linear term $Z$ cannot increase on that prefix either.
\end{itemize}

Sending the dummy to uniform preserves this bound since its mass changes by a log ratio $O(1/n)$. The uniform reserve is fixed.

\para{Later positions}
An interval-only query could change membership when the voter deviates. Instead for each interval with $r$ starting at $J+1$ and doubling, run \eqref{root} on the entire order with $Q=k r^{-1/6}$. Use the measure $d x$ padded uniformly to $dQ$. For a name at position in $[r,2r)$ with full prefix mass in $x$ below one, the sum of preceding hazards is bounded by a constant by concavity with at most $2r$ positions. The fraction of deficient rows and the uniform compensation bound \eqref{uniform} follow as before. The total late cost is $O_c(J^{-1/6})$.

For any \emph{fixed} order, along the root interpolation the absolute derivative of $\log h_{ic}(x)$ is at most $4Q/n$. Indeed the preceding sum costs at most $\|\dot x\|_1/3\le2Q/n$, and the current term costs at most $|\dot x_c|/(3(x_c+1/r))\le3Q/(2n)$. The all-failed probability has log derivative at most $2Q/n$. Thus on fixed orders all coordinates of the padded measure change by factors at most $e^{4Q/n}$.

Holding the root fixed, a voter maximizes the mass on each true prefix by reporting truthfully. Draw the independent success indicators for all names. If any name in a true prefix succeeds, the truthful order chooses one in that prefix. If none succeeds the only other way to choose there is the report-independent uniform fallback. Compare the changed and original reports at the \emph{new} root, then change the root back holding the old reports fixed. This proves the required one-sided factor for each late purchase. All compensations are fixed, and the total after padding is independent of reports, so final normalization preserves the bound. Choose $J$ large then $B_0$ large for the budget. Since $n\eta/k\to\infty$, the fixed constants in $\exp(O(k/n))$ suffice. Taking $c\uparrow1/\kappa$ and using the unrestricted bound in \eqref{dual} proves the theorem.

\section{A test for a finite electorate}\label{entry}

One can use the shared allowance to construct a lottery without solving the implicit equations. This gives a finite lower bound to compare with $Q_*$. The price of the simpler procedure in the example below is an extra logarithm in a sparsity condition.

Take a desired raw gain $T>0$, a head of length $1\le J\le m$, a factor $1<u\le x=e^\eta$ and a reserve $0<\lambda<T$. Recall that $N=n/B$. Write
\[
 h=\sum_{r=J+1}^m\frac1r,\qquad q=\log_u(1+T/\lambda).
\]
For $1\le r\le J$ compute the entry weights
\[
 t_r=\max\left\{u,\max_{1\le j\le n}
       \frac{1+T-N/(j-1+1/r)}{u^{j-1}}\right\},
 \qquad s_r=\max\{t_r,t_1/u\}.
\]
The maximum runs over integer counts. Put
\[
 V=1+\lambda+\frac{nT}{m}\left(J+\frac{(J+1)h}{q}\right).
\]

\begin{prop}\label{finiteentry}
We have $G\ge T/V$ if
\[
 \sum_{r=1}^J(s_r-u)\le m\beta,\qquad
 (J+1)\lambda N\ge qT,\qquad uV\le x(1+\lambda).
\]
The middle condition can be omitted for $J=m$.
\end{prop}

\begin{proof}
For each name count its head appearances $j$. Take $y=1$ if $j=0$, otherwise $y=\min\{1+T,u^{j-1}s_r\}$ with $r$ its worst head rank. Let $a$ be the sum of its reciprocal ranks on rows where it occurs after the head. Give the name weight
\[
                         y+v,\qquad v=\min\{T+\lambda,\lambda u^{(J+1)a}\}.
\]
Draw in proportion to these weights.

Adding a head appearance to a positive count multiplies the uncapped head weight by a number in $[1,u]$, since the seeds decrease weakly and $s_1/s_J\le u$. Deletion cannot increase it, and a rank change at fixed count costs factor at most $u$. Capping preserves these bounds. Entry from zero costs factor $u$ plus at most $s_r-u$. Each new name uses a distinct rank on the replacement ballot. The tail weight changes by factor at most $u$ since $(J+1)a$ changes by at most one. Thus on every event the raw weights cost factor $u$ and additive $m\beta$.

Every weight is at least $1+\lambda$. There are at most $Jn$ nonempty counts and the sum of $a$ over names is $nh$. By the chord up to saturation, $v-\lambda\le T(J+1)a/q$, also valid after saturation. The normalizer therefore lies in $[m(1+\lambda),mV]$. This gives \eqref{private} in both directions.

Fix a benchmark. Let $U$ be its total utility on rows with a head appearance and $W$ the rest. For $j>0$, $U\le B(j-1+1/r)$, so $(T-y+1)U\le n$ by the entry table. This holds trivially when $j=0$. The unit reserve on all names thus pays this cost. With the excess $y-1$ on the benchmark it pays $TU$. Also $W\le Ba$. If $a\ge q/(J+1)$ the excess $v-\lambda$ covers $TW$. Otherwise $TW\le TBq/(J+1)\le\lambda n$ when $J<m$, covered by the remaining reserve. For $J=m$ there is no tail. Divide by the normalizer.
\end{proof}

For the two-edit example in Section~\ref{many}, take the subrange $n^2\ln m=o(m)$. Fix $0<c<193/240$, $T=cn$, small fixed $\lambda>0$, $u=(1-\delta)x$ with small $\delta>0$ and then fixed $J$ with $(J+1)\lambda>3c$. We have $q\to3$, $V\to1+\lambda$. In $t_r$ the term at one occurrence is eventually negative. Those at three or more are $O(n^{1/3})$, as are $u$ and the floor $t_1/u$. Thus
\[
       \frac{x}{n}\sum_{r=1}^J(s_r-u)
         \longrightarrow \frac1{1-\delta}\sum_{r=1}^J(c-r/(r+1))_+<\frac12
\]
for sufficiently small $\delta$, uniformly in the choice of fixed $J$ since the infinite sum at $193/240$ equals $1/2$. All three tests eventually pass. Letting $\lambda$ decrease and $c$ approach $193/240$ recovers the sharp ratio on this subrange. A failed finite test does not rule out another lottery.

\section{Remaining questions}

The integer comparison and the group constraints play different roles. A least likely name suffices under pure privacy when the gain is much smaller than $R$. At the critical scale, forcing that name to win rarely also forces the rule to reserve mass for the entire pool. A comparison on a different electorate could lose this constraint.

The all-size bounds leave open sharp constants when $n$ is comparable to $k$ and the attainable gain is comparable to $R$. For approximate privacy the shared allowance changes the sparse integer equivalent. We do not have a sharp transition when $\ln(R/z)$ stays bounded. The deviation result is an achievability comparison in the indicated regime. It does not identify the complete tradeoff between expected utility gains and social welfare.

The \href{https://github.com/joshnunley/private-winner/tree/v1.0.0}{companion (v1.0.0)} gives Lean proofs of finite implications for count coverage, normalization of an event and the scalar inequalities at a balanced price. In Section~\ref{many} it derives the joint test from the first-edit privacy inequalities and the individual completion bounds. It proves the four-charge upper bound $193/240$ for the example and the converse finite comparison \eqref{factor} for a given edit count from the adjacent terms of the integer minimum. The derivation of those completion bounds, construction of lotteries, passage to limits, sensitivity estimates for implicit lotteries and transfer to strategic reports are written arguments. The finite construction of Section~\ref{entry} is also proved on paper. The small exact examples supply no premises.


\begin{thebibliography}{99}
\bibitem{previous} J. Nunley.
How much can a voter gain when a lottery protects welfare? Unpublished manuscript.
\end{thebibliography}
\end{document}